\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{hyperref}
\usepackage{enumitem}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}

\newcommand{\D}{\mathbb D}
\newcommand{\R}{\mathbb R}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\coeff}{\operatorname{coeff}}
\title{The Exact Minimax Resolution Curve for a Known Spectral Line Merging into a Continuum}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: 0009-0004-1291-515X}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study deterministic recovery of the mass of a known atom as its location approaches a known continuum. The unknown object is a positive measure of total mass at most one supported on $[0,b]\cup\{b+g_\delta\}$, and the data are its raw moments through degree $N$, each corrupted by an adversarial absolute error at most $\delta$. If $L=\log(1/\delta)$, $N\geq\kappa L$ with fixed $\kappa>1/\log(1/b)$, and $g_\delta L^2\to u\in[0,\infty)$, then the deterministic minimax absolute risk converges to
\[
\frac{1}{1+\cosh(c_b\sqrt u)}.
\]
Here $c_b$ is the square-root coefficient of the complementary harmonic measure at the right endpoint of the slit $[0,b]$ in the unit disk. The proof combines an exact real Hahn--Banach/Riesz duality, a positive Jordan-pair indistinguishability argument using the zeroth moment, a global subharmonic Green-function lower bound, and an annulus-reflection construction whose Taylor truncation fits the finite moment budget. We also prove the same limit at the stated budget coefficient and derive the fixed-gap logarithmic exponent.
\end{abstract}
\noindent\textbf{Keywords.} inverse problems, raw moments, spectral resolution, optimal recovery.

\section{Problem and main result}
Fix $b\in(0,1)$. For each sufficiently small $\delta>0$, let $g_\delta>0$ and $a_\delta=b+g_\delta<1$, and put
\[
K_\delta=[0,b]\cup\{a_\delta\}.
\]
The unknown measure $\mu$ is a positive finite Borel measure supported on $K_\delta$ with $\mu(K_\delta)\leq1$. The target is the known-site atom mass $w(\mu)=\mu(\{a_\delta\})$. We observe
\[
\widehat m_k=\int_{K_\delta}x^k\,d\mu(x)+e_k,
\qquad |e_k|\leq\delta,\quad k=0,\ldots,N,
\]
where the errors are deterministic, coordinatewise, and absolute. In particular, the zeroth moment is observed with the same error bound. Let $R_{N,\delta}$ be the infimum, over all estimators (linear or nonlinear), of the worst-case absolute error over all admissible measures and error vectors.

Set $L=\log(1/\delta)$ and assume
\[
N\geq\kappa L,\qquad \kappa>\frac{1}{\log(1/b)},\qquad g_\delta L^2\longrightarrow u\in[0,\infty).
\]
Let $\Omega=\D\setminus[0,b]$. Write $\omega(a)$ for the harmonic measure at $a\in(b,1)$ of the full slit boundary component (both banks) relative to the unit-circle boundary, and set $\alpha(a)=1-\omega(a)$. The endpoint coefficient
\[
c_b=\lim_{s\downarrow0}\frac{\alpha(b+s)}{\sqrt{s}}
\]
exists and is strictly positive, as shown below.

\begin{theorem}[Exact moving-edge minimax limit]
Under the assumptions above,
\begin{equation}
\boxed{\lim_{\delta\downarrow0}R_{N,\delta}
=\frac{1}{1+\cosh(c_b\sqrt u)}.}
\label{eq:main}
\end{equation}
The limit holds along every integer schedule satisfying the stated lower bound on $N$.
\end{theorem}

The theorem concerns only a known atom location and known support class. It does not address unknown atom location, relative or stochastic noise, or inference of a physical mass gap.

\section{Polynomial duality and two-sided risk bounds}
For a real polynomial $p(x)=\sum_{k=0}^N c_kx^k$, define
\begin{equation}
Q_{N,\delta}=\inf_{\deg p\leq N}\left(\|\mathbf 1_{\{a_\delta\}}-p\|_{C(K_\delta)}+\delta\sum_{k=0}^N|c_k|\right).
\label{eq:Q}
\end{equation}
The indicator is continuous on $K_\delta$ because $a_\delta$ is isolated. The real Banach-space distance formula applied to $C(K_\delta)\oplus_1\R^{N+1}$, with norm $\|(v,c)\|=\|v\|_\infty+\delta\|c\|_1$, gives
\begin{equation}
Q_{N,\delta}=\sup\left\{\int\mathbf 1_{\{a_\delta\}}\,d\nu:
\begin{array}{l}\nu\text{ real signed},\ \|\nu\|_{\TV}\leq1,\\
|\int x^k\,d\nu|\leq\delta,\quad k=0,\ldots,N
\end{array}\right\}.
\label{eq:dual}
\end{equation}
Indeed, the dual norm is $\max\{\|\nu\|_{\TV},\delta^{-1}\|\lambda\|_\infty\}$, and annihilating the graph $(p,-\coeff(p))$ forces $\lambda_k=\int x^k\,d\nu$. The feasible set is weak-star compact, so the supremum is attained.

A polynomial $p$ defines the linear estimator $\sum c_k\widehat m_k$, whose worst-case error is bounded by the objective in \eqref{eq:Q}. Thus $R_{N,\delta}\leq Q_{N,\delta}$. Conversely, let $\nu$ attain \eqref{eq:dual}, and write $\nu=\nu^+-\nu^-$. The $k=0$ constraint gives $|\nu(K_\delta)|\leq\delta$, and hence
\[
\nu^\pm(K_\delta)=\frac{\|\nu\|_{\TV}\pm\nu(K_\delta)}2
\leq\frac{1+\delta}{2}.
\]
With $\lambda=2/(1+\delta)$, the measures $\mu_\pm=\lambda\nu^\pm$ are both admissible positive measures. Their moment vectors differ coordinatewise by at most $2\delta/(1+\delta)$, so their midpoint is a common observation vector with error at most $\delta/(1+\delta)\leq\delta$ for either measure. Their target masses differ by $\lambda Q_{N,\delta}$. Every estimator therefore has worst-case error at least half this separation. We have proved
\begin{equation}
\boxed{\frac{Q_{N,\delta}}{1+\delta}\leq R_{N,\delta}\leq Q_{N,\delta}.}
\label{eq:bridge}
\end{equation}
This step is valid for arbitrary nonlinear estimators and is where inclusion of $m_0$ matters.

\section{Lower bound: global Green-function estimate}
Let $G_I$ be the Green function of $\mathbb C\setminus[-1,1]$ with pole at infinity, extended continuously by zero on $[-1,1]$. It is a globally defined nonnegative subharmonic function and, for real $t\geq1$,
\[
G_I(t)=\arcosh(t).
\]
For arbitrary complex $w$ with $|w|\leq R$, the conformal map $w\mapsto w+\sqrt{w^2-1}$ and the elementary estimate
\[
|w+\sqrt{w^2-1}|\leq |w|+\sqrt{|w|^2+1}
\]
give the correct outer bound
\begin{equation}
G_I(w)\leq\log\left(R+\sqrt{R^2+1}\right)=\arsinh R.
\label{eq:asinh}
\end{equation}
In particular, equality holds at $w=iR$. This distinction is essential: the real target value uses $\arcosh$, whereas the outer-circle bound for complex polynomial values uses $\arsinh$.

Let $p$ be any real polynomial of degree at most $N$, and write
\[
r=\|\mathbf 1_{\{a_\delta\}}-p\|_{C(K_\delta)}+\delta\|\coeff(p)\|_1.
\]
If $r<1/2$, then $|p|\leq r$ on the slit, $p(a_\delta)\geq1-r$, and $|p(z)|\leq r/\delta$ on $|z|=1$. Apply the subharmonic maximum principle to $G_I(p(z)/r)$ in $\Omega$. The slit boundary value is zero; by \eqref{eq:asinh}, the outer boundary value is at most $\arsinh(1/\delta)$. Harmonic measure gives
\[
\arcosh\frac{1-r}{r}\leq G_I\left(\frac{p(a_\delta)}r\right)
\leq\alpha(a_\delta)\arsinh(1/\delta).
\]
Solving for $r$, and noting that the resulting bound is automatic if $r\geq1/2$, yields
\[
Q_{N,\delta}\geq\frac{1}{1+\cosh(\alpha(a_\delta)\arsinh(1/\delta))}.
\]
Together with \eqref{eq:bridge},
\begin{equation}
R_{N,\delta}\geq\frac{1}{1+\delta}\frac{1}{1+\cosh(\alpha(a_\delta)\arsinh(1/\delta))}.
\label{eq:lower}
\end{equation}
No analytic branch of $\arcosh(p/r)$ is used.

\section{The slit-tip square-root law}
The function $\alpha$ is harmonic in $\Omega$, equals zero on both banks of the slit, and is positive in the domain. Near the right endpoint $b$, the local coordinate $w=\sqrt{z-b}$ straightens the slit into a smooth boundary. In the $w$-coordinate, odd reflection across the boundary gives a harmonic analytic expansion. Its first normal derivative is nonzero by the Hopf boundary lemma. Along the positive real approach this gives
\begin{equation}
\alpha(b+s)=c_b\sqrt{s}+o(\sqrt{s}),\qquad c_b>0.
\label{eq:tip}
\end{equation}
Consequently, if $g_\delta L^2\to u$, then
\[
L\alpha(a_\delta)\to c_b\sqrt u,
\qquad \arsinh(1/\delta)=L+\log2+o(1).
\]
Equation \eqref{eq:lower} therefore implies
\begin{equation}
\liminf_{\delta\downarrow0}R_{N,\delta}
\geq\frac{1}{1+\cosh(c_b\sqrt u)}.
\label{eq:liminf}
\end{equation}

\section{Upper bound: annulus reflection and finite Taylor budget}
Let $\rho\in(0,1)$ be the inner radius of an annulus conformally equivalent to $\Omega$. Choose a conjugation-symmetric conformal map
\[
\phi:\Omega\longrightarrow\{w:\rho<|w|<1\}
\]
that maps the slit to the inner boundary, the unit circle to the outer boundary, and the real gap $(b,1)$ to the positive radial segment, with $\phi(b)=\rho$. By symmetry it may be chosen so that $\phi(\bar z)=\overline{\phi(z)}$; hence $F_n$ is real on the real interval and its Taylor coefficients are real, as required by the real moment problem. Then
\begin{equation}
\alpha(a)=\frac{\log(\phi(a)/\rho)}{\log(1/\rho)},\qquad b<a<1.
\label{eq:harmonic-annulus}
\end{equation}
For each integer $n\geq1$, put
\begin{equation}
F_n(z)=\frac{\phi(z)^n+\rho^{2n}\phi(z)^{-n}}2.
\label{eq:Fn}
\end{equation}
For a point $x$ in the open slit, the two prime-end boundary values are conjugate and lie on $|w|=\rho$; thus they are paired by $w\mapsto\rho^2/w$. The expression \eqref{eq:Fn} is invariant under this involution, so its two traces agree and it glues holomorphically across the open slit. It is bounded at both slit endpoints, which are therefore removable. Thus $F_n$ extends holomorphically to the unit disk. On the slit and outer circle,
\begin{equation}
\sup_{[0,b]}|F_n|\leq\rho^n,
\qquad \sup_{|z|=1}|F_n(z)|\leq1.
\label{eq:boundary-F}
\end{equation}
For $a_\delta>b$, let $t_\delta=\log(\phi(a_\delta)/\rho)$. Then
\begin{equation}
F_n(a_\delta)=\rho^n\cosh(nt_\delta),\qquad
 t_\delta=\alpha(a_\delta)\log(1/\rho).
\label{eq:target-F}
\end{equation}

Write $F_n(z)=\sum_{k\geq0}f_{k,n}z^k$. Since $\|F_n\|_{H^\infty(\D)}\leq1$, its $H^2$ coefficient norm is at most one. For the degree-$M$ Taylor polynomial $P_{n,M}$, Cauchy--Schwarz gives
\begin{equation}
\sum_{k=0}^M|f_{k,n}|\leq\sqrt{M+1},\qquad
\sup_{|z|\leq a_\delta}|F_n(z)-P_{n,M}(z)|
\leq\frac{a_\delta^{M+1}}{\sqrt{1-a_\delta^2}}.
\label{eq:taylor}
\end{equation}
Choose $\kappa'$ with $1/\log(1/b)<\kappa'<\kappa$ and a fixed $C>2$, and set
\[
n_\delta=\left\lfloor\frac{L-C\log L}{\log(1/\rho)}\right\rfloor,
\qquad M_\delta=\lfloor\kappa'L\rfloor.
\]
For small enough $\delta$, $M_\delta\leq N$, and
\[
\rho^{n_\delta}\asymp\delta L^C,
\qquad n_\delta t_\delta
=\alpha(a_\delta)(L-C\log L+O(1))\to c_b\sqrt u.
\]
Moreover, with $\beta_\delta=\kappa'\log(1/a_\delta)$, one has $\beta_\delta\to\kappa'\log(1/b)>1$. Hence the Taylor tail in \eqref{eq:taylor}, divided by $\rho^{n_\delta}$, is $O(\delta^{\beta_\delta-1}L^{-C})=o(1)$.

Define
\[
p_\delta(z)=\frac{P_{n_\delta,M_\delta}(z)}
{\rho^{n_\delta}[1+\cosh(n_\delta t_\delta)]}.
\]
Equations \eqref{eq:boundary-F}--\eqref{eq:taylor} imply
\[
\|\mathbf 1_{\{a_\delta\}}-p_\delta\|_{C(K_\delta)}
\leq\frac{1+o(1)}{1+\cosh(n_\delta t_\delta)}.
\]
The coefficient term obeys
\[
\delta\|\coeff(p_\delta)\|_1
\leq O\left(\frac{L^{1/2-C}}{1+\cosh(n_\delta t_\delta)}\right)
=o\left(\frac{1}{1+\cosh(n_\delta t_\delta)}\right).
\]
It follows that
\[
\limsup_{\delta\downarrow0}Q_{N,\delta}
\leq\frac{1}{1+\cosh(c_b\sqrt u)}.
\]
Using $R_{N,\delta}\leq Q_{N,\delta}$ and combining with \eqref{eq:liminf} proves the theorem.

\section{The budget boundary and fixed gaps}
Write $A=\log(1/\rho)$. For any $b<a\leq a_*<1$, put
$M=\lfloor L/\log(1/a)\rfloor$ and $n=\lfloor(L-\frac12\log L)/A\rfloor$.
Whenever $N\ge M$, the preceding polynomial, with these indices, gives
\[
 R_{N,\delta}\le
 \frac{1+O(L^{-1/2})+O(1)}
 {1+\cosh(nA\alpha(a))}.
\]
Indeed $a^{M+1}\le\delta$, $\rho^n\ge\delta\sqrt L$ and
$\sqrt{M+1}=O(\sqrt L)$ uniformly. For fixed $a$, combining with
\eqref{eq:lower} yields
\[
 R_{N,\delta}=\delta^{\alpha(a)+o(1)}.
\]
In particular this includes $b=3/5$, $a=7/10$, even at the coefficient
$1/\log(10/7)$. This sufficient budget need not be minimal.

For the moving site instead take $M=\lfloor L/\log(1/b)\rfloor$ and
$n=\lfloor(L-2\log L)/A\rfloor$. Since $g_\delta=O(L^{-2})$,
$(a_\delta/b)^{M+1}=\exp(O(L^{-1}))$. The tail divided by $\rho^n$
is now $O(L^{-2})$ and the noise term before the hyperbolic denominator
is $O(L^{-3/2})$. This proves \eqref{eq:main} also at equality in the
budget coefficient, including $u=0$ for strictly positive gaps.

\section{An alternative fixed-site construction}

Here $b=3/5$, $a=7/10$, $\omega=\omega(a)$ and $\mathcal M$ denotes the corresponding measure class. Let $G_{\D}$ be the unit-disk Green kernel, with convention
\[
G_{\D}(z,x)=\log\left|\frac{1-xz}{z-x}\right|,
\qquad x\in [0,b],\ z\in\D.
\]
Let $\sigma$ be the Green equilibrium probability measure of the regular compact interval $[0,b]$, and let
\[
U(z)=\int_{[0,b]}G_{\D}(z,x)\,d\sigma(x).
\]
Write $V>0$ for its equilibrium constant. Regularity of the interval implies that $U=V$ continuously on all of $[0,b]$. On $\Omega$, $U/V$ is harmonic, with boundary values one on the slit and zero on the unit circle. Therefore
\begin{equation}\label{eq:Ua}
U(a)=V\omega.
\end{equation}

Choose a triangular array $x_{1,n},\ldots,x_{n,n}\in [0,b]$ whose empirical measures
\[
\sigma_n=\frac1n\sum_{j=1}^n\delta_{x_{j,n}}
\]
converge weak-star to $\sigma$; quantile discretization of the nonatomic equilibrium measure is one choice. Put
\[
U_n(z)=\frac1n\sum_{j=1}^nG_{\D}(z,x_{j,n}).
\]
Since $x\mapsto G_{\D}(a,x)$ is continuous on $[0,b]$, weak-star convergence gives
\begin{equation}\label{eq:Ua_n}
U_n(a)\longrightarrow V\omega.
\end{equation}
We also require a uniform lower estimate on the full continuum:
\begin{equation}\label{eq:uniform}
\inf_{z\in [0,b]}U_n(z)\geq V-o(1).
\end{equation}
To prove it, for $T>0$ define $G_T(z,x)=\min\{G_{\D}(z,x),T\}$. This is continuous on $[0,b]\times [0,b]$, including the diagonal. For fixed $T$, weak-star convergence and compactness of the family $\{G_T(z,\cdot):z\in [0,b]\}\subset C([0,b])$ imply uniform convergence of its integrals:
\[
\sup_{z\in [0,b]}\left|\int G_T(z,x)\,d\sigma_n(x)-
\int G_T(z,x)\,d\sigma(x)\right|\to0.
\]
The continuous functions $U_T(z)=\int G_T(z,x)\,d\sigma(x)$ increase pointwise to $U(z)=V$ on compact $[0,b]$. Dini's theorem gives uniform convergence $U_T\to V$. Since $G_{\D}\geq G_T$, first choosing $T$ large and then $n$ large proves (\ref{eq:uniform}); a diagonal choice fixes one triangular array with this property.

Define the finite real Blaschke products
\[
B_n(z)=\prod_{j=1}^n\frac{z-x_{j,n}}{1-x_{j,n}z}.
\]
Then $|B_n(z)|=e^{-nU_n(z)}$, and all factors are positive at $a$. Equations (\ref{eq:Ua_n})--(\ref{eq:uniform}) yield
\begin{equation}\label{eq:Bbounds}
B_n(a)=e^{-n(V\omega+o(1))}>0,
\qquad
\sup_{x\in [0,b]}|B_n(x)|\leq e^{-n(V-o(1))}.
\end{equation}

\section{Taylor truncation and finite moment budget}
Set $F_n=B_n/B_n(a)$ and write its Taylor series in the disk as
\[
F_n(z)=\sum_{k=0}^{\infty}d_{k,n}z^k.
\]
Because $B_n$ is a finite inner function, $\|B_n\|_{H^2}=1$, and hence
\[
\left(\sum_{k\geq0}|d_{k,n}|^2\right)^{1/2}=|B_n(a)|^{-1}.
\]
For the degree-$M$ Taylor truncation $P_{n,M}(z)=\sum_{k=0}^Md_{k,n}z^k$, Cauchy--Schwarz gives
\begin{align}
\|\coeff(P_{n,M})\|_1&\leq\sqrt{M+1}|B_n(a)|^{-1},\label{eq:l1}\\
\sup_{|z|\leq a}|F_n(z)-P_{n,M}(z)|&\leq
|B_n(a)|^{-1}\frac{a^{M+1}}{\sqrt{1-a^2}}.\label{eq:tail}
\end{align}
Fix any $C>V/\log(1/a)$ and take $M_n=\lceil Cn\rceil$. By (\ref{eq:Bbounds})--(\ref{eq:tail}),
\[
\sup_{|z|\leq a}|F_n(z)-P_{n,M_n}(z)|
\leq\exp\{-n[C\log(1/a)-V\omega]+o(n)\}
=o(e^{-nV(1-\omega)}),
\]
because $C\log(1/a)>V$. In particular, $P_{n,M_n}(a)=1+o(1)$ and is nonzero for all sufficiently large $n$. Normalize by the actual truncated value:
\[
\widetilde P_n(z)=\frac{P_{n,M_n}(z)}{P_{n,M_n}(a)}.
\]
Then $\widetilde P_n(a)=1$ exactly. Equations (\ref{eq:Bbounds})--(\ref{eq:tail}) imply
\[
\sup_{x\in [0,b]}|\widetilde P_n(x)|
\leq e^{-nV(1-\omega)+o(n)},\qquad
\|\coeff(\widetilde P_n)\|_1
\leq\sqrt{M_n+1}\,e^{nV\omega+o(n)}.
\]
Use the finite-moment estimator
\[
\widehat w_n=\sum_{k=0}^{M_n}[x^k]\widetilde P_n(x)\,\widehat m_k.
\]
Since $\widetilde P_n(a)=1$, positivity and the mass bound give
\[
\sup_{\mu\in\mathcal M,\,\|e\|_\infty\leq\delta}
|\widehat w_n-w(\mu)|
\leq e^{-nV(1-\omega)+o(n)}
+\delta\sqrt{M_n+1}\,e^{nV\omega+o(n)}.
\]
With $L=\log(1/\delta)$ and $n=\lfloor L/V\rfloor$, the right side is $\delta^{1-\omega+o(1)}$.

Finally,
\[
M_n=\left(\frac{C}{V}+o(1)\right)L.
\]
Given any fixed $\kappa>1/\log(1/a)$, choose
\[
\frac{V}{\log(1/a)}<C<\kappa V.
\]
Then $M_n\leq N(\delta)$ for all sufficiently small $\delta$ whenever $N(\delta)\geq\kappa L$. Since $a=7/10$, this is precisely $\kappa>1/\log(10/7)$. No unmeasured moment is used.

\section{Comparison}
Grabovsky and Hovsepyan \cite{GH} derive continuation exponents for analytic functions under Hilbert space constraints. The annulus mechanism is shared. Here the polynomial coefficients price errors in individual moments, and positivity together with the zeroth observation controls the passage to arbitrary estimators. Lawrence \cite{Law} uses convex duality for spectral bounds. Our target is the minimax risk for one specified site, including its transition as the gap closes.
\section*{Declarations}
\noindent Funding. No external funding was received.\\
Conflicts of interest. The author declares no conflicts of interest.\\
Data availability. All arguments are analytical. No datasets were generated.\\
AI assistance. The author directed the research through conversations with an AI assistant. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author checked and understood some, but not all, parts of the work.

\end{document}